\documentclass[11pt]{article}
\PassOptionsToPackage{pdfusetitle}{hyperref}
\usepackage{amsmath}
\usepackage{amsfonts,amssymb,amsthm,color,dsfont,amsbsy}
\usepackage{mathrsfs}

\usepackage[T1]{fontenc}
\usepackage{mlmodern} 

\usepackage{caption}
\makeatletter
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\ }  % add dot visually
\makeatother

\makeatletter
\def\numberline#1{\hb@xt@\@tempdima{#1.\hfil}}
\makeatother
\usepackage[dvipsnames]{xcolor} 
\definecolor{bleudefrance}{rgb}{0.19, 0.35, 0.9}

\usepackage{geometry}
\usepackage{hyperref}
\hypersetup{
  colorlinks = true,
  allcolors = blue,
}

\usepackage[all, knot, color]{xy}

\usepackage{amscd}
\usepackage{mathtools}
\usepackage{bm}
\usepackage{eucal}
\usepackage{extpfeil}
\usepackage{float}

\usepackage{tikz}
\usetikzlibrary{cd, calc, knots}
\usetikzlibrary{shapes.geometric}
\usetikzlibrary{decorations, decorations.markings} 
\usetikzlibrary{arrows, arrows.meta}
\tikzset{
    partial ellipse/.style args={#1:#2:#3}{
        insert path={+ (#1:#3) arc (#1:#2:#3)}
    }
}

\tikzset{->-/.style={decoration={
markings,
mark=at position #1 with {\arrow{>}}},postaction={decorate}}}
\tikzset{-<-/.style={decoration={
markings,
mark=at position #1 with {\arrow{<}}},postaction={decorate}}}
\tikzset{-<<-/.style={decoration={
markings,
mark=at position #1 with {\arrow{-latex}}},postaction={decorate}}}
\usetikzlibrary{shapes.geometric}
\usepackage{graphicx}

\usepackage{enumitem}

\theoremstyle{definition}

\numberwithin{equation}{section}

\def\cC{\mathcal{C}}

\def\1{{\mathds{1}}}

\def\Mp2{{\operatorname{Mp}_2(\BZ)}}

\def\SU{{\operatorname{SU}}}

\def\irr{{\operatorname{Irr}}}

\usepackage{diagbox}
\usepackage{graphics}

\usepackage{leftidx}
\usepackage{tcolorbox}

\newcommand{\BZ}{\mathbb{Z}}

\usepackage{microtype}

\SetSymbolFont{stmry}{bold}{U}{stmry}{m}{n}

\makeatletter
\author{}
\date{}
\renewcommand{\@maketitle}{%
  \begin{center}%
    \let\footnote\thanks
    {\LARGE\bfseries\boldmath \@title\par}%
    \ifx\@author\@empty\else
      \medskip
      {\large\lineskip.5em\begin{tabular}[t]{c}\@author\end{tabular}\par}%
    \fi
    \ifx\@date\@empty\else
      \medskip
      {\large \@date\par}%
    \fi
  \end{center}%
}
\makeatother

\usepackage{booktabs,pdflscape}
\definecolor{accent}{HTML}{105B93}
\definecolor{markzero}{HTML}{B53C26}
\hypersetup{pdfstartview=Fit,pdfview=Fit}
\newcommand{\focus}[1]{{\color{accent}\boldsymbol{#1}}}
\newcommand{\hit}[1]{{\color{markzero}\boldsymbol{#1}}}
\newcommand{\ii}{\mathrm{i}}
\title{Unit dimension and zeros of the \texorpdfstring{$S$}{S}-matrix}
\author{GPT-6.3 Astra, prompt by Yilong Wang\footnote{I asked AI to search for these examples, then edited the AI-generated note for human reading.}}
\date{}

\begin{document}
\maketitle
Let $\cC$ be a modular fusion category with $S$-matrix $S$, and let $X \in \irr(\cC)$ be a simple object. We call a column of $S$ \emph{zero-free} if all its entries are nonzero. We give examples showing that neither of the following conditions implies the other.
\begin{enumerate}
  \setlength{\itemsep}{0pt}
  \item[(1)] The column $(S_{YX})_{Y \in \irr(\cC)}$ is zero-free.
  \item[(2)] The quantum dimension $d_X$ of $X$ is an algebraic unit.
\end{enumerate}
If $d_X$ is an algebraic unit, we say $X$ has \emph{unit dimension}. Note that when $\cC$ is weakly integral, both conditions are equivalent to the invertibility of $X$ by \cite[Thm.~6.1]{GNN} and \cite[Prop.~8.27]{ENO}.

In Section 1, we use $\SU(2)_{10}$ to show (2) does not imply (1). In Section 2, we use $(E_6)_6$ to show (1) does not imply (2). We use the unnormalized $S$-matrix so that $S_{\1\1}=1$, so $d_X=S_{\1 X}$.

\begingroup

\setlength{\abovedisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}

\section{Unit dimension does not imply a zero-free \texorpdfstring{$S$}{S}-column}
Order the simples $V_0,V_1,\ldots,V_{10}$ of $\SU(2)_{10}$ by highest weight. The Kac--Peterson formula \cite[Prop.~4.6(d)]{KP} gives
\[S_{ab}=\frac{\sin((a+1)(b+1)\pi/12)}{\sin(\pi/12)},\; 0\le a,b\le 10.\]
Put $q=e^{2\pi\ii/24}$ and write
\[u=q+q^{-1},\; v=q^2+q^{-2},\; w=q^3+q^{-3}.\]
\par\smallskip
\begingroup\centering
\setlength{\arraycolsep}{3.9pt}
\renewcommand{\arraystretch}{.92}
\resizebox{.92\linewidth}{!}{$\displaystyle S=\begin{pmatrix}
  1 & \focus{u} & 1+v & u+w & 2+v & 2u & 2+v & u+w & 1+v & u & 1 \\
  u & \focus{u+w} & 2u & u+w & u & 0 & -u & -u-w & -2u & -u-w & -u \\
  1+v & \focus{2u} & 1+v & 0 & -1-v & -2u & -1-v & 0 & 1+v & 2u & 1+v \\
  u+w & \focus{u+w} & 0 & -u-w & -u-w & 0 & u+w & u+w & 0 & -u-w & -u-w \\
  2+v & \focus{u} & -1-v & -u-w & 1 & 2u & 1 & -u-w & -1-v & u & 2+v \\
  2u & \hit{0} & -2u & 0 & 2u & 0 & -2u & 0 & 2u & 0 & -2u \\
  2+v & \focus{-u} & -1-v & u+w & 1 & -2u & 1 & u+w & -1-v & -u & 2+v \\
  u+w & \focus{-u-w} & 0 & u+w & -u-w & 0 & u+w & -u-w & 0 & u+w & -u-w \\
  1+v & \focus{-2u} & 1+v & 0 & -1-v & 2u & -1-v & 0 & 1+v & -2u & 1+v \\
  u & \focus{-u-w} & 2u & -u-w & u & 0 & -u & u+w & -2u & u+w & -u \\
  1 & \focus{-u} & 1+v & -u-w & 2+v & -2u & 2+v & -u-w & 1+v & -u & 1
\end{pmatrix}$}
\par\endgroup\smallskip
\noindent Numerically, to four decimal places,
\par\smallskip
\begingroup\centering
\setlength{\arraycolsep}{3.5pt}
\renewcommand{\arraystretch}{.96}
\resizebox{.92\linewidth}{!}{$\displaystyle S\approx\begin{pmatrix}
  1.0000 & \focus{1.9319} & 2.7321 & 3.3461 & 3.7321 & 3.8637 & 3.7321 & 3.3461 & 2.7321 & 1.9319 & 1.0000 \\
  1.9319 & \focus{3.3461} & 3.8637 & 3.3461 & 1.9319 & 0 & -1.9319 & -3.3461 & -3.8637 & -3.3461 & -1.9319 \\
  2.7321 & \focus{3.8637} & 2.7321 & 0 & -2.7321 & -3.8637 & -2.7321 & 0 & 2.7321 & 3.8637 & 2.7321 \\
  3.3461 & \focus{3.3461} & 0 & -3.3461 & -3.3461 & 0 & 3.3461 & 3.3461 & 0 & -3.3461 & -3.3461 \\
  3.7321 & \focus{1.9319} & -2.7321 & -3.3461 & 1.0000 & 3.8637 & 1.0000 & -3.3461 & -2.7321 & 1.9319 & 3.7321 \\
  3.8637 & \hit{0} & -3.8637 & 0 & 3.8637 & 0 & -3.8637 & 0 & 3.8637 & 0 & -3.8637 \\
  3.7321 & \focus{-1.9319} & -2.7321 & 3.3461 & 1.0000 & -3.8637 & 1.0000 & 3.3461 & -2.7321 & -1.9319 & 3.7321 \\
  3.3461 & \focus{-3.3461} & 0 & 3.3461 & -3.3461 & 0 & 3.3461 & -3.3461 & 0 & 3.3461 & -3.3461 \\
  2.7321 & \focus{-3.8637} & 2.7321 & 0 & -2.7321 & 3.8637 & -2.7321 & 0 & 2.7321 & -3.8637 & 2.7321 \\
  1.9319 & \focus{-3.3461} & 3.8637 & -3.3461 & 1.9319 & 0 & -1.9319 & 3.3461 & -3.8637 & 3.3461 & -1.9319 \\
  1.0000 & \focus{-1.9319} & 2.7321 & -3.3461 & 3.7321 & -3.8637 & 3.7321 & -3.3461 & 2.7321 & -1.9319 & 1.0000
\end{pmatrix}$}
\par\endgroup\smallskip
\noindent Take $X=V_1$, the fundamental object. The first entry of the \textcolor{accent}{second column} gives
\[d_X=u=2\cos(\pi/12)=\sqrt{2+\sqrt3},\; d_X^{-1}=\sqrt{2-\sqrt3}.\]
Thus $d_X^4-4d_X^2+1=0$, so $d_X$ is an algebraic unit. The \emph{sixth} entry, in row $V_5$, is
\[S_{5,1}=\frac{\sin(6\cdot 2\pi/12)}{\sin(\pi/12)}=\hit{0}.\]
\endgroup

\section{A zero-free \texorpdfstring{$S$}{S}-column does not imply unit dimension}

\begingroup
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}
The category $\cC=(E_6)_6$ has rank $139$. Its simples are indexed by the dominant weights $\lambda$ with $\ell(\lambda)=\lambda_1+2\lambda_2+2\lambda_3+3\lambda_4+2\lambda_5+\lambda_6\le6$.

Let $X$ be the adjoint simple object, labelled by the second fundamental weight $\omega_2=(0,1,0,0,0,0)$ of $E_6$. With $z=e^{2\pi\ii/18}$ and $t=z+z^{-1}$, its quantum dimension and twist are
\[d_X=6+4t=6+8\cos(\pi/9),\qquad \theta_X=e^{2\pi\ii h_X}=e^{4\pi\ii/3}.\]
The Weyl vector is $\rho=(1,1,1,1,1,1)$. The conformal weight is $h_X=(\omega_2,\omega_2+2\rho)/36=2/3$.

\medskip
\noindent\textbf{The $X$-column.}
In the adjoint representation, the zero weight has multiplicity six and each root has multiplicity one. By the Kac--Peterson formula \cite[Prop.~4.6(d)]{KP} and the Weyl character formula \cite[(2.1a--c)]{Gannon}, we have
\[
 S_{\lambda X}=d_\lambda\left(6+\sum_{\alpha\in\Phi}z^{-(\alpha,\lambda+\rho)}\right),\qquad
 d_\lambda=\prod_{\alpha\in\Phi^+}\frac{\sin\bigl(\pi(\alpha,\lambda+\rho)/18\bigr)}{\sin\bigl(\pi(\alpha,\rho)/18\bigr)},
\]
where $\lambda=(\lambda_1,\ldots,\lambda_6)\in\mathbb Z_{\ge0}^6$ satisfies $\lambda_1+2\lambda_2+2\lambda_3+3\lambda_4+2\lambda_5+\lambda_6\le6$, and
\[
\begin{aligned}
\Phi&=\Bigl\{(a_1,\ldots,a_6)\in\mathbb Z^6\ \Bigm|\ \textstyle\sum_{i=1}^6 a_i^2-a_1a_3-a_2a_4-a_3a_4-a_4a_5-a_5a_6=1\Bigr\},\\
\Phi^+&=\{(a_1,\ldots,a_6)\in\Phi\mid a_i\ge0\text{ for all }i\}.
\end{aligned}
\]
Here $\lambda=\sum_i\lambda_i\omega_i$ and $\alpha=\sum_i a_i\alpha_i$, where $\omega_i$ are the fundamental weights and $\alpha_i$ are the simple roots, normalized by $(\alpha_i,\alpha_i)=2$. Thus $(\alpha,\lambda+\rho)=\sum_i a_i(\lambda_i+1)$ and $(\alpha,\rho)=\sum_i a_i$.

Therefore, one can write a simple program to calculate $S_{\lambda X}$ for each $\lambda$. Some entries share the same value. For each value we list all the corresponding weights, writing the six coordinates of each weight as a string of digits. For example, \texttt{010000} denotes $\omega_2$.
\begin{itemize}[leftmargin=1.45em,itemsep=12pt,parsep=0pt,topsep=9pt]
\raggedright
\item $S_{\lambda X}=6+4t\approx 13.51754$ for $\lambda={}$\texttt{000000, 000006, 600000}.\\*
Since \texttt{000000} labels the tensor unit, this value is the quantum dimension $d_X$.

\item $S_{\lambda X}=2+20t+12t^2\approx 81.97277$ for $\lambda={}$\texttt{010000, 000014, 401000}.

\item $S_{\lambda X}=6+16t+8t^2\approx 64.32687$ for\\*
$\lambda={}$\texttt{000001, 000005, 000101, 000102, 001012, 010010, 010012, 011000, 100000},\\*
\phantom{$\lambda={}$}\texttt{100005, 100100, 100102, 200100, 200101, 201010, 211000, 500000, 500001}.

\item $S_{\lambda X}=14+28t+12t^2\approx 109.00785$ for\\*
$\lambda={}$\texttt{000002, 000004, 200000, 200004, 400000, 400002}.

\item $S_{\lambda X}=2+32t+20t^2\approx 132.78211$ for\\*
$\lambda={}$\texttt{000010, 001000, 001004, 010004, 400010, 410000}.

\item $S_{\lambda X}=14+52t+28t^2\approx 210.62652$ for $\lambda={}$\texttt{100001, 100004, 400001}.

\item $S_{\lambda X}=6+28t+16t^2\approx 115.13621$ for $\lambda={}$\texttt{000003, 300000, 300003}.

\item $S_{\lambda X}=18+48t+24t^2\approx 192.98062$ for\\*
$\lambda={}$\texttt{000011, 000013, 010001, 010003, 100011, 100013, 101000, 101001, 101002},\\*
\phantom{$\lambda={}$}\texttt{101003, 110000, 110002, 200011, 210001, 300011, 301000, 301001, 310000}.

\item $S_{\lambda X}=8+36t+20t^2\approx 146.29965$ for $\lambda={}$\texttt{000100, 000103, 300100}.

\item $S_{\lambda X}=16+60t+32t^2\approx 241.78996$ for\\*
$\lambda={}$\texttt{001001, 001003, 100010, 100012, 110001, 110003, 201001, 300010, 310001}.

\item $S_{\lambda X}=14+64t+36t^2\approx 261.43586$ for\\*
$\lambda={}$\texttt{100002, 100003, 200001, 200003, 300001, 300002}.

\item $S_{\lambda X}=10+44t+24t^2\approx 177.46308$ for\\*
$\lambda={}$\texttt{000012, 010002, 200012, 201000, 201002, 210000}.

\item $S_{\lambda X}=2-4t-4t^2\approx -19.64590$ for\\*
$\lambda={}$\texttt{000020, 002000, 002002, 020002, 200020, 220000}.

\item $S_{\lambda X}=8+48t+28t^2\approx 197.10898$ for $\lambda={}$\texttt{001002, 200010, 210002}.

\item $S_{\lambda X}=-2-8t-4t^2\approx -31.16344$ for $\lambda={}$\texttt{001010, 011002, 210010}.

\item $S_{\lambda X}=8+12t+4t^2\approx 44.68098$ for $\lambda={}$\texttt{000022, 020000, 202000}.

\item $S_{\lambda X}=24+72t+36t^2\approx 286.47094$ for $\lambda={}$\texttt{200002}.

\item $S_{\lambda X}=-8-12t-4t^2\approx -44.68098$ for\\*
$\lambda={}$\texttt{000021, 020001, 100021, 102000, 102001, 120000}.

\item $S_{\lambda X}=-22-76t-40t^2\approx -306.11683$ for\\*
$\lambda={}$\texttt{000110, 001100, 001101, 010101, 100110, 110100}.

\item $S_{\lambda X}=-18-48t-24t^2\approx -192.98062$ for\\*
$\lambda={}$\texttt{000111, 000200, 001011, 010100, 011001},\\*
\phantom{$\lambda={}$}\texttt{101010, 101100, 110010, 110011, 111001}.

\item $S_{\lambda X}=-14-40t-20t^2\approx -159.81719$ for $\lambda={}$\texttt{002001, 100020, 120001}.

\item $S_{\lambda X}=-8-24t-12t^2\approx -95.49031$ for $\lambda={}$\texttt{010011, 101011, 111000}.

\item $S_{\lambda X}=-36t-24t^2\approx -152.42800$ for $\lambda={}$\texttt{100101}.

\item $S_{\lambda X}=-12t-8t^2\approx -50.80933$ for $\lambda={}$\texttt{000030, 003000, 030000}.

\item $S_{\lambda X}=-8-48t-28t^2\approx -197.10898$ for\\*
$\lambda={}$\texttt{001020, 002010, 010020, 012000, 020010, 021000}.

\item $S_{\lambda X}=-24-108t-60t^2\approx -438.89894$ for $\lambda={}$\texttt{011010}.
\end{itemize}
\endgroup

\newpage
\noindent The following table records the $26$ distinct values of $S_{\lambda X}$ and their multiplicities. The multiplicity of each value is the number of weights $\lambda$ listed for it above.
\begin{center}
\renewcommand{\arraystretch}{1.06}
\begin{tabular*}{.83\linewidth}{@{\extracolsep{\fill}}rrc@{}}
\toprule
$S_{\lambda X}$ & Approximation & Multiplicity\\
\midrule
$6+4t$ & $13.51754$ & 3 \\
$2+20t+12t^2$ & $81.97277$ & 3 \\
$6+16t+8t^2$ & $64.32687$ & 18 \\
$14+28t+12t^2$ & $109.00785$ & 6 \\
$2+32t+20t^2$ & $132.78211$ & 6 \\
$14+52t+28t^2$ & $210.62652$ & 3 \\
$6+28t+16t^2$ & $115.13621$ & 3 \\
$18+48t+24t^2$ & $192.98062$ & 18 \\
$8+36t+20t^2$ & $146.29965$ & 3 \\
$16+60t+32t^2$ & $241.78996$ & 9 \\
$14+64t+36t^2$ & $261.43586$ & 6 \\
$10+44t+24t^2$ & $177.46308$ & 6 \\
$2-4t-4t^2$ & $-19.64590$ & 6 \\
$8+48t+28t^2$ & $197.10898$ & 3 \\
$-2-8t-4t^2$ & $-31.16344$ & 3 \\
$8+12t+4t^2$ & $44.68098$ & 3 \\
$24+72t+36t^2$ & $286.47094$ & 1 \\
$-8-12t-4t^2$ & $-44.68098$ & 6 \\
$-22-76t-40t^2$ & $-306.11683$ & 6 \\
$-18-48t-24t^2$ & $-192.98062$ & 10 \\
$-14-40t-20t^2$ & $-159.81719$ & 3 \\
$-8-24t-12t^2$ & $-95.49031$ & 3 \\
$-36t-24t^2$ & $-152.42800$ & 1 \\
$-12t-8t^2$ & $-50.80933$ & 3 \\
$-8-48t-28t^2$ & $-197.10898$ & 6 \\
$-24-108t-60t^2$ & $-438.89894$ & 1 \\
\bottomrule
\end{tabular*}
\end{center}

The multiplicities sum to $139$. Since $t=2\cos(\pi/9)$, we have $t^3-3t=2\cos(\pi/3)=1$. The cubic $x^3-3x-1$ has no rational root and is therefore irreducible over $\mathbb Q$. Hence $1,t,t^2$ are linearly independent over $\mathbb Q$, so all $26$ values in the table are nonzero. Thus the $X$-column is zero-free.

Substituting $t=(d_X-6)/4$ into the cubic gives the minimal polynomial $x^3-18x^2+60x+8$ of $d_X$. The norm of $d_X$ is therefore $-8$, so $X$ does not have unit dimension.

\end{document}